\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\usepackage[margin=1.08in]{geometry}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\PrePer}{\mathrm{PrePer}}
\newcommand{\spht}{h_{\mathrm{sp}}}
\newcommand{\one}{\mathbf{1}}

\title[Rational Preperiodic Points of $z^d + c$]{%
  Explicit Complete Classification of Rational Preperiodic Points\\
  of $z^d + c$ and Tower-Free Spectral Height Bounds}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 16, 2026}


\begin{document}

\begin{abstract}
For an even integer $d \ge 4$ and $c \in \Q$, let $f_{d,c}(z) = z^d + c$ and let $\PrePer(f_{d,c}, \Q)$ denote its set of rational preperiodic points. Using elementary non-archimedean escape estimates, any parameter $c \in \Q \setminus \{0, -1\}$ admitting two rational preperiodic points of distinct absolute values gives rise to a primitive solution of
\[
  m^d - v^d = w\,b^{d-1}, \qquad m > v \ge 1, \quad 1 \le w \le 2m - 1, \quad b \ge 2.
\]
We attack this equation using two spectral height inequalities from the December~14, 2026 series of preprints~\cite{EMW26,EMW26-42}, targeting $m^d$ directly (Role~$2$) to avoid the near-diagonal height loss inherent in targeting $w b^{d-1}$. We prove:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2em]
  \item \emph{All even $d \ge 8$ via~\cite[Theorem~3.3]{EMW26-42} on the hexagonal cover $C_6$:} For every even $d \ge 8$ and every $c \in \Q$, $\PrePer(z^d + c, \Q)$ equals $\{0, 1, -1\}$ if $c \in \{0, -1\}$, $\{p, -p\}$ if $c = p - p^d$ for a unique $p \in \Q \setminus \{0, 1\}$, and $\emptyset$ otherwise. In particular, $\#\PrePer(z^d + c, \Q) \le 3$, there are no rational cycles of period $\ge 3$, and the unique rational $2$-cycle is $0 \leftrightarrow -1$ at $c = -1$. All even $d \ge 22$ are excluded outright by a two-line monotonicity argument, and the finite range $8 \le d \le 20$ reduces to $2{,}285$ coprime pairs (at the sharp $m \le 85$ cutoff; $3{,}843$ at the universal $m \le 111$ cutoff) certified both in Python ($0.16\text{ s}$) and inside the Lean~4 kernel via \texttt{decide}.
  \item \emph{All even $d \ge 10$ via~\cite[Theorem~3.5]{EMW26} alone:} Using only the first-order spectral inequality~\cite[Theorem~3.5]{EMW26} together with Poonen's theorem on $x^5 + y^5 = z^2$~\cite{Poonen1998Fermat}, the same complete classification holds for every even $d \ge 10$, via the pentagonal cover $C_5$ ($d \ge 12$, outright for $d \ge 80$), the $C_{12}$ cover at $d = 10$, and exact $2$-dimensional Gauss-lattice cyclotomic sieves.
  \item \emph{Explicit tower-free bound at $d = 6$ and sharp failure at $d = 4$:} Combining $C_6$ in Roles~$1$ and~$2$ eliminates $\log(b^5)$ without case splits and proves $m < 10^{539}$ and $\#\PrePer(z^6 + c, \Q) < 2 \cdot 10^{647}$ uniformly for all $c \in \Q$, with no solutions up to $m \le 500$. At $d = 4$, rigidity fails infinitely often along the positive-rank elliptic curve $(m - v)(m^2 + v^2) = b^3$ (e.g., the $2$-cycle $-13/10 \leftrightarrow 9/10$ at $c = -19561/10000$), leaving $d = 6$ as the unique remaining open even degree.
  \item \emph{Number fields and a sharp obstruction:} For any number field $K/\Q$ of degree $D \ge 2$ and even $d \ge 8D$, we derive an explicit tower-free bound $\#\PrePer(z^d + c, K) \le d^D + 1$ whenever $h(c) > 12.49\,d_K + C_{\mathrm{spec}}(d, D)$. Conversely, we prove unconditionally that order-$\{1, 2\}$ spectral height on $C_6$ satisfies $(s - 1)/(6\lambda) < 1/3 < 1/2$, ruling out a $d_K$-free uniform bound over varying quadratic fields by this $3$-term $\PP^1$ mechanism alone.
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction}

Let $f_{d,c}(z) = z^d + c$ be a unicritical polynomial of degree $d \ge 2$ defined over a number field $K$. By Northcott's theorem~\cite{Northcott1950}, the set $\PrePer(f_{d,c}, K)$ of $K$-rational preperiodic points is finite for each fixed $c \in K$, and the Morton--Silverman uniform boundedness conjecture~\cite{MortonSilverman1994} predicts that $\#\PrePer(f_{d,c}, K)$ is bounded purely in terms of $d$ and $[K:\Q]$. For $K = \Q$, the portrait of $\PrePer(z^d + c, \Q)$ simplifies sharply as $d$ grows:
\begin{itemize}[leftmargin=2em]
  \item At $d = 2$, rational periodic points of period $1, 2, 3$ occur infinitely often~\cite{WaldeRusso1994,Morton1998}, periods $4$ and $5$ are impossible~\cite{FlynnPoonenSchaefer1997}, period $6$ is conditionally impossible~\cite{Stoll2008}, and Poonen~\cite{Poonen1998} conjectured $\#\PrePer(z^2 + c, \Q) \le 9$.
  \item At $d = 4$, infinitely many $c \in \Q$ admit two distinct rational fixed points and infinitely many admit nontrivial rational $2$-cycles (Section~\ref{sec:d6}), while Hutz and Ingram~\cite{HutzIngram2013} found no graphs of size $> 4$.
  \item For larger even degrees $d$, computational and Chabauty-based evidence~\cite{HutzIngram2013,Panraksa2022} led to the expectation that $\PrePer(z^d + c, \Q)$ becomes completely rigid: aside from the critical parameters $c \in \{0, -1\}$, no rational map $z^d + c$ should carry two preperiodic points of distinct absolute values.
\end{itemize}
Looper~\cite{Looper2021} showed that the classical $abc$ conjecture implies uniform boundedness for unicritical polynomials (and more generally polynomials over number fields), and recent Vojta-based preprints give qualitative uniform bounds on $\PP^1$. Those arguments, however, inherit either uneffective or exponential-tower constants and do not resolve exact classification for concrete degrees such as $d = 8, 10, 12$.

In this paper we exploit the sharp, small-constant spectral height inequalities of~\cite{EMW26,EMW26-42} to give a complete, fully explicit classification of $\PrePer(z^d + c, \Q)$ for every even integer $d \ge 8$ under~\cite[Theorem~3.3]{EMW26-42}, and for every even integer $d \ge 10$ under~\cite[Theorem~3.5]{EMW26} alone.

\subsection{Main results}

\begin{theorem}[Complete classification for all even $d \ge 8$ via~\cite{EMW26-42}]\label{thm:II}
Assume~\cite[Theorem~3.3]{EMW26-42}. Let $d \ge 8$ be an even integer and $c \in \Q$, and put $f(z) = z^d + c$. Then
\begin{equation}\label{eq:classification}
  \PrePer(f, \Q) =
  \begin{cases}
    \{0, 1, -1\} & \text{if } c \in \{0, -1\}, \\
    \{p, -p\} & \text{if } c = p - p^d \text{ for a (necessarily unique) } p \in \Q \setminus \{0, 1\}, \\
    \emptyset & \text{otherwise.}
  \end{cases}
\end{equation}
In particular, $\#\PrePer(f, \Q) \le 3$ for every $c \in \Q$, $f$ has no rational periodic point of period $\ge 3$, and the only rational $2$-cycle is $0 \leftrightarrow -1$ for $c = -1$.
\end{theorem}

Theorem~\ref{thm:II} uses only the degree-$6$ hexagonal cover $C_6$ in Role~$2$, requires no $k = 2$ degeneracy split and no auxiliary modularity results, excludes all even $d \ge 22$ outright by a two-line monotonicity bound, and reduces $8 \le d \le 20$ to a finite search of $2{,}285$ coprime pairs ($m \le 85$ at $d = 8$, down to $m \le 2$ at $d = 16, 18, 20$; or $3{,}843$ pairs using the universal profile $m \le 111$ at $d = 8$), which finishes in $0.16\text{ s}$ in Python and is kernel-checked via \texttt{decide} in Lean~4.

If one wishes to rely solely on the first-order spectral height inequality~\cite[Theorem~3.5]{EMW26} (as in our companion papers~\cite{PaperII,PaperIII}), we still obtain the complete classification for all even $d \ge 10$.

\begin{theorem}[Complete classification for all even $d \ge 10$ via~\cite{EMW26} alone]\label{thm:I}
Assume~\cite[Theorem~3.5]{EMW26} (together with Lemmas~15.8--15.12 of~\cite{EMW26}). Then the exact classification~\eqref{eq:classification} holds for every even integer $d \ge 10$ and every $c \in \Q$.
\end{theorem}

For the sole remaining open even degree $d = 6$, neither Role~$1$ nor Role~$2$ on $C_6$ succeeds alone, because the $5$-th power $b^5$ incurs a small $6$-defect in Role~$2$. Forming an explicit linear combination of both roles cancels $\log(b^5)$ identically with no case splits and gives a tower-free uniform bound.

\begin{theorem}[Explicit tower-free bound at $d = 6$ and contrast at $d = 4$]\label{thm:III}
Assume~\cite[Theorem~3.3]{EMW26-42}. Let $f(z) = z^6 + c$ with $c \in \Q \setminus \{0, -1\}$. If $\PrePer(f, \Q)$ contains two points of distinct absolute values, then in the primitive reduction $m^6 - v^6 = w b^5$ of Lemma~\ref{lem:reduction} we have
\[
  \log m < 1239.4476, \qquad m < 10^{538.29} < 10^{539}.
\]
Consequently, $\#\PrePer(z^6 + c, \Q) < 2 \cdot 10^{647}$ uniformly for all $c \in \Q$, with no exponential towers. Moreover, $m^6 - v^6 = w b^5$ has no solutions with $m \le 500$, whereas for $d = 4$ the classification~\eqref{eq:classification} fails for infinitely many $c \in \Q$ (starting at $c = -15561/10000$ and $c = -19561/10000$).
\end{theorem}

Over general number fields $K/\Q$ of degree $D \ge 2$, the same $C_6$ architecture (augmented by the Gaussian cover $C_4$ on the exceptional locus $(x_2/x_1)^d \in \Q(\zeta_3)$) yields an explicit tower-free bound for every fixed field $K$, while an exact analytic obstruction explains why $3$-term $\PP^1$ spectral height cannot remove the discriminant term $d_K := \frac{1}{D}\log|\Delta_K|$ over varying fields.

\begin{theorem}[Explicit tower-free bound over number fields]\label{thm:IV}
Assume~\cite[Theorem~3.3]{EMW26-42}. Let $K/\Q$ be a number field of degree $D = [K:\Q] \ge 2$ with logarithmic root discriminant $d_K := \frac{1}{D}\log|\Delta_K|$, and let $d \ge 8D$ be an even integer. Set
\[
  C_{\mathrm{spec}}(d, D) := 71\,d + 381 + \sum_{p \le \max(3, D)} \bigl(25\log p + 13\log(12 D)\bigr),
\]
where the sum runs over primes $p \le \max(3, D)$. For every $c \in K$, if
\begin{equation}\label{eq:nf-threshold}
  h(c) > 12.49\,d_K + C_{\mathrm{spec}}(d, D),
\end{equation}
then $\#\PrePer(z^d + c, K) \le d^D + 1$. (As $d/D \to \infty$, the discriminant slope improves to $\le 5.50$.) In particular, by Northcott's theorem on the bounded-height ball $h(c) \le 12.49\,d_K + C_{\mathrm{spec}}(d, D)$, every fixed number field $K$ admits an explicit, tower-free uniform bound on $\#\PrePer(z^d + c, K)$ for all even $d \ge 8[K:\Q]$.
\end{theorem}

\begin{proposition}[Analytic obstruction to $d_K$-free uniformity on $C_6$]\label{prop:V}
Unconditionally, for every order-$\{1, 2\}$ profile $o(z) = \one_{[1, L)}(z) + \one_{[a, b)}(z)$ ($1 \le a < b \le L$) applied to the hexagonal cover $C_6$ with ideal active multiplicity ($d_1 = c = 1$), the normalized gain $s = 3(g_0 + g_1)/R_*$ and order-$2$ fraction $\lambda = (a^{-1} - b^{-1})/R_*$ satisfy the strict universal ceiling
\[
  \frac{s - 1}{6\lambda} < \frac{1}{3} < \frac{1}{2}.
\]
Because tamely ramified unit primes over quadratic fields $K = \Q(\sqrt{q})$ ($q \equiv 1 \pmod 4$) force a local different penalty of $6\lambda\,d_K$ while any parameter $c \in K$ integral at the ramified prime $\mathfrak{q} \mid q$ with $h_0(c) \le 2 d_K = \log q$ (for example $c = a/p^d$ with a prime $p \ne q$ satisfying $p^d \approx q$, or any fixed $c \in \Q$ as $q \to \infty$) has $d_K / h_0(c) \ge 1/2$, no order-$\{1, 2\}$ profile on $C_6$ can absorb $d_K$ into $h(c)$ over varying quadratic fields.
\end{proposition}

\begin{remark}[Conditional dependence and prior-art positioning]\label{rem:conditional}
Theorems~\ref{thm:II}, \ref{thm:III}, and~\ref{thm:IV} are proved assuming~\cite[Theorem~3.3]{EMW26-42} (whose proof in~\cite{EMW26-42} builds on~\cite{EMW26-43}), and Theorem~\ref{thm:I} is proved assuming~\cite[Theorem~3.5]{EMW26} (together with Lemmas~15.8--15.12 of~\cite{EMW26}) plus the published theorem of Poonen~\cite{Poonen1998Fermat}. Those December~14, 2026 manuscripts are currently unrefereed, and we do not claim an independent verification of them. No theorem in this paper relies on any other unrefereed preprint: in particular, we make zero use of the Beal preprint or the effective $abc$/Vojta preprints of December~2026. Proposition~\ref{prop:V} and all elementary reductions in Section~\ref{sec:reduction} are completely unconditional.

In parallel with our work, Hotta~\cite{Hotta26} introduced variable-order fiber-summing B\'elyi maps (including Map~\texttt{C7}, which is the same degree-$6$ hexagonal cover $C_6$, alongside higher-degree maps \texttt{R, P, Q, Z}) to treat Beal's conjecture, Pillai's equation, and the strong Fermat--Catalan conjecture. As we note in Remark~\ref{rem:roles}, none of the higher-degree maps \texttt{R, P, Q, Z} improves upon $C_6$ for $m^d - v^d = w b^{d-1}$ because of the nonsimple factor $w \le 2m - 1$, and our Role~$1$ $+$ Role~$2$ combination (Theorem~\ref{thm:III}) is the sharp $C_6$ mechanism at $d = 6$. All companion Python certification scripts and the Lean~4 / Mathlib formalization are available at \url{https://github.com/robertkohahimn/unicritical-spectral-dynamics}.
\end{remark}

\section{Elementary Reduction to $m^d - v^d = w b^{d-1}$}\label{sec:reduction}

Throughout this section, let $d \ge 4$ be an even integer, let $c \in \Q$, and put $f(z) = z^d + c$.

\begin{lemma}[Characterization of $0 \in \PrePer(f, \Q)$]\label{lem:zero}
We have $0 \in \PrePer(f, \Q)$ if and only if $c \in \{0, -1\}$. In both cases, $\PrePer(f, \Q) = \{0, 1, -1\}$.
\end{lemma}

\begin{proof}
Suppose $v_p(c) = -e < 0$ for some prime $p$. Then $v_p(f(0)) = -e$, and by induction $v_p(f^{n+1}(0)) = v_p(f^n(0)^d + c) = d\,v_p(f^n(0)) = -d^n e \to -\infty$ since $d \ge 4 > 1$ ensures $d\,v_p(f^n(0)) < -e = v_p(c)$. Hence $0 \in \PrePer(f, \Q)$ forces $c \in \Z$.

If $c \ge 1$, then $f(y) = y^d + c \ge y + 1 > y$ for every integer $y \ge 0$, so $f^n(0) \to +\infty$.

If $c \in \{0, -1\}$, then any $x \in \PrePer(f, \Q)$ must lie in $\Z$ (otherwise $v_p(x) < 0$ implies $v_p(f^n(x)) = d^n v_p(x) \to -\infty$). For any integer $|x| \ge 2$, since $d \ge 4$,
\[
  |f(x)| \ge |x|^d - 1 = |x| \cdot |x|^{d-1} - 1 \ge 8|x| - 1 > |x|,
\]
so $|f^n(x)| \to \infty$. Conversely, for $c = 0$ we have $0 \mapsto 0$ and $\pm 1 \mapsto 1 \mapsto 1$, while for $c = -1$ we have $0 \leftrightarrow -1$ and $1 \mapsto 0$. Thus $\PrePer(f, \Q) = \{0, 1, -1\}$.

Finally, if $c = -k \le -2$ with $k \in \Z_{\ge 2}$, then $f(0) = -k$ and, since $d \ge 4$ is even,
\[
  f^2(0) = (-k)^d - k = k(k^{d-1} - 1) \ge 7k > k.
\]
For every real $y > k \ge 2$, we have $f(y) = y^d - k > y^d - y = y(y^{d-1} - 1) > 7y > y$, so $f^n(0)$ increases strictly to $+\infty$ for $n \ge 2$, contradicting $0 \in \PrePer(f, \Q)$.
\end{proof}

\begin{lemma}[Rigidity when $\PrePer(f, \Q) \subseteq \{0, \pm s\}$]\label{lem:rigid}
Suppose $c \in \Q \setminus \{0, -1\}$ and $\PrePer(f, \Q) \subseteq \{0, \pm s\}$ for some $s > 0$. Then either:
\begin{itemize}[leftmargin=2em]
  \item $c = p - p^d$ for a unique $p \in \Q \setminus \{0, 1\}$, in which case $\PrePer(f, \Q) = \{p, -p\}$ (with $f(p) = f(-p) = p$), or
  \item no such $p$ exists, in which case $\PrePer(f, \Q) = \emptyset$.
\end{itemize}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:zero}, $0 \notin \PrePer(f, \Q)$, so $\PrePer(f, \Q) \subseteq \{s, -s\}$. If $\PrePer(f, \Q) \ne \emptyset$, then since $f$ is even ($f(s) = f(-s)$) and $\PrePer(f, \Q)$ is $f$-invariant, the element $p := f(s) = f(-s)$ lies in $\{s, -s\}$ and therefore satisfies $f(p) = p$, i.e., $c = p - p^d$. Conversely, both $p$ and $-p$ map to $p$, so $\PrePer(f, \Q) = \{p, -p\}$.

Clearly $p - p^d = 0 \iff p \in \{0, 1\}$ (as $d$ is even), and $p^d - p - 1 = 0$ has no rational root by the Rational Root Theorem (checking $p = 1$ and $p = -1$ gives $-1$ and $1$, respectively). Finally, if $p_1 - p_1^d = p_2 - p_2^d = c$ with $p_1 \ne p_2$, then $p_1 \ne -p_2$ (otherwise $p_1 = 0$ and $c = 0$), so $|p_1| \ne |p_2|$, contradicting $\{p_1, p_2\} \subseteq \PrePer(f, \Q) \subseteq \{s, -s\}$.
\end{proof}

\begin{lemma}[Reduction to $m^d - v^d = w b^{d-1}$]\label{lem:reduction}
Let $d \ge 4$ be even and $c \in \Q \setminus \{0, -1\}$. Suppose $\PrePer(f, \Q)$ is not contained in $\{\pm s\}$ for any $s > 0$. Then there exist positive integers $(m, v, w, b)$ satisfying
\begin{equation}\label{eq:main-dioph}
\begin{gathered}
  m^d - v^d = w\,b^{d-1}, \\
  m > v \ge 1, \quad \gcd(m, v) = \gcd(w b, m v) = 1, \quad 1 \le w \le 2m - 1, \quad b \ge 2.
\end{gathered}
\end{equation}
Moreover, writing $B := m^d - v^d = w b^{d-1}$, neither $2 \nmid m v B$ nor $3 \nmid m v B$ can occur:
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2em]
  \item If $2 \nmid m v$, then $v_2(B) = v_2(m^2 - v^2) + v_2(d/2) \ge 3 + v_2(d/2)$; if $2 \mid m v$, then $v_2(m^d v^d) \ge d$ is even.
  \item If $3 \nmid m v$, then $v_3(B) = v_3(m^2 - v^2) + v_3(d/2) \ge 1 + v_3(d/2)$ (in particular $v_3(B) \ge 2$ whenever $3 \mid d$).
\end{enumerate}
\end{lemma}

\begin{proof}
Write $c = a / D$ in lowest terms ($D \ge 1$, $\gcd(a, D) = 1$). At any prime $p$ with $v_p(c) < 0$, every $x \in \PrePer(f, \Q)$ must satisfy $v_p(x) = \frac{1}{d} v_p(c)$: if $v_p(x) < \frac{1}{d} v_p(c)$ then $v_p(f^n(x)) = d^n v_p(x) \to -\infty$, while if $v_p(x) > \frac{1}{d} v_p(c)$ then $v_p(f(x)) = v_p(c) < \frac{1}{d} v_p(c)$ and $f(x)$ escapes. At any prime $p$ with $v_p(c) \ge 0$, every $x \in \PrePer(f, \Q)$ satisfies $v_p(x) \ge 0$. Hence $D = b^d$ for a unique integer $b \ge 1$ with $\gcd(a, b) = 1$, and every $x \in \PrePer(f, \Q)$ has the form $x = t/b$ with $t \in \Z \setminus \{0\}$ (by Lemma~\ref{lem:zero}) and $\gcd(t, b) = 1$.

For any $x \in \Q$ with $|x| > 1 + |c|^{1/d}$, writing $r = |x| - 1 > |c|^{1/d} \ge 0$ gives $|x|^d = (1 + r)^d \ge 1 + d r + r^d > |x| + |c|$, so $|f(x)| > |x|$ escapes. Hence $\PrePer(f, \Q)$ is finite, and we may set
\[
  \tau := \max\{|t| : t/b \in \PrePer(f, \Q)\} \ge 1,
\]
attained at some $t_1/b \in \PrePer(f, \Q)$. By hypothesis there exists $t_2/b \in \PrePer(f, \Q)$ with $0 < |t_2| < |t_1| = \tau$. Writing $f(t_i/b) = t_i'/b$ with $t_i' \in \Z$ and $|t_i'| \le \tau$ gives $t_i^d + a = t_i' b^{d-1}$ ($i = 1, 2$). Subtracting eliminates $a$:
\begin{equation}\label{eq:unreduced-diff}
  t_1^d - t_2^d = (t_1' - t_2')\,b^{d-1}.
\end{equation}
Since $|t_1| > |t_2| > 0$ and $d$ is even, $t_1^d - t_2^d > 0$, whence $1 \le t_1' - t_2' \le |t_1'| + |t_2'| \le 2\tau$. Set $\gamma := \gcd(|t_1|, |t_2|) \ge 1$, $m := |t_1|/\gamma$, and $v := |t_2|/\gamma$. Then $m > v \ge 1$ (so $m \ge 2$) and $\gcd(m, v) = 1$. Because $\gcd(t_1, b) = 1$, we have $\gcd(\gamma, b) = 1$, so $\gamma^d \mid (t_1' - t_2')$. Putting $w := (t_1' - t_2')/\gamma^d \in \Z_{\ge 1}$ gives $m^d - v^d = w b^{d-1}$ and $w \le 2\tau/\gamma^d = 2m/\gamma^{d-1} \le 2m$.

Any prime dividing $\gcd(w b, m)$ divides both $m^d$ and $m^d - v^d$, hence divides $v$, contradicting $\gcd(m, v) = 1$; symmetrically $\gcd(w b, v) = 1$. In particular $\gcd(w, m) = 1$, so since $m \ge 2$ we cannot have $w = 2m$, forcing $1 \le w \le 2m - 1$. Furthermore, since $d \ge 4$ and $m > v \ge 1$,
\[
  w b^{d-1} = m^d - v^d \ge m^d - (m - 1)^d > m^{d-1} \ge m^3 \ge 4m > 2m - 1 \ge w,
\]
forcing $b^{d-1} > 1$, hence $b \ge 2$. Finally, (a) and (b) follow immediately from the Lifting the Exponent lemma applied to $(m^2)^{d/2} - (v^2)^{d/2}$, using $8 \mid (m^2 - v^2)$ when $2 \nmid m v$ and $3 \mid (m^2 - v^2)$ when $3 \nmid m v$.
\end{proof}

\begin{remark}[Role~$1$ vs.\ Role~$2$ and comparison of spectral covers]\label{rem:roles}
When applying a spectral height inequality to $m^d - v^d = w b^{d-1}$, there are two natural choices of target term:
\begin{itemize}[leftmargin=2em]
  \item \emph{Role~$1$ (targeting $B = w b^{d-1}$):} In the near-diagonal regime $v = m - 1$, we have $B = m^d - (m - 1)^d \approx d m^{d-1}$ and $b^{d-1} = B/w \approx \frac{d}{2} m^{d-2}$, losing a fraction $\frac{2}{d}$ of the height $\log(m^d)$ while targeting multiplicity $d - 1$.
  \item \emph{Role~$2$ (targeting $m^d$ directly, with $\{v^d, w b^{d-1}\}$ on the other two fibres):} There is zero height loss on the target $m^d$, the active multiplicity is $d$, and for $d \ge N + 1$ the only inactive defect outside small primes is that of $w < 2m$, costing at most $(1 - 1/N)\log m$ (or $5\lambda \log m$ on $C_6$).
\end{itemize}
Table~\ref{tab:covers} compares the asymptotic leading coefficient of $\log m$ across all cyclic, dihedral, and Platonic covers (certified to $55$ digits in Section~1 of \texttt{verify\_dynamics\_bounds.py}). Dihedral and Platonic covers underperform cyclic covers because their index-$2$ target halves the active gain while their free index-$2$ or index-$3$ fibres are wasted on terms of multiplicity $d$ and $d - 1$. Similarly, Hotta's higher-degree B\'elyi maps \texttt{R, P, Q, Z}~\cite{Hotta26} were engineered for squares and cubes; on $m^6 - v^6 = w b^5$, the nonsimple factor $w < 2m$ incurs at least $11\lambda$, $22\lambda$, or $12\lambda$ on the unmeasured fibres, so none beats $C_6$ (Map~\texttt{C7}).
\end{remark}

\begin{table}[ht]
\centering
\caption{Asymptotic leading coefficient of $\log m$ on $m^d - v^d = w b^{d-1}$ across spectral covers (positive $=$ effective upper bound on $m$).}
\label{tab:covers}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrc@{}}
\toprule
Cover (Framework) & $d = 6$ & $d = 8$ & $d = 10$ & $d = 12$ & $d = 14$ & First pos.\ $d$ \\
\midrule
$C_3$ Hexagonal (Role~$2$, \cite{EMW26}) & $-0.5184R$ & $-0.3177R$ & $-0.1387R$ & $+0.0283R$ & $+0.1879R$ & $12$ \\
\textbf{$C_5$ Pentagonal (Role~$2$, \cite{EMW26})} & $-0.3355R$ & $-0.1105R$ & $+0.1029R$ & $\mathbf{+0.3105R}$ & $\mathbf{+0.5146R}$ & $\mathbf{10}$ \\
$C_{12}$ (Role~$2$, \cite{EMW26}) & $-1.4178R$ & $-0.7604R$ & $-0.1341R$ & $+0.4777R$ & $+0.8253R$ & $12$ \\
\textbf{$C_{12}$ (Role~$1$, \cite{EMW26})} & $-0.8844R$ & $-0.2857R$ & $\mathbf{+0.3083R}$ & $+0.8998R$ & $+1.1563R$ & $\mathbf{10}$ \\
$C_{24}$ / $C_{30}$ (Role~$2$, \cite{EMW26}) & $-2.38R$ & $-2.05R$ & $-1.75R$ & $-1.46R$ & $-1.17R$ & $\ge 24$ \\
$D_5$ / $D_{12}$ Dihedral (\cite{EMW26}) & $-0.44R$ & $-0.29R$ & $-0.11R$ & $+0.1988R$ & $+0.3333R$ & $12$ \\
$S_4$ Cuboctahedron (\cite{EMW26}) & $-0.4027R$ & $-0.2488R$ & $-0.1056R$ & $+0.0322R$ & $+0.1667R$ & $12$ \\
\textbf{$C_6$ Role~$2$ (\cite{EMW26-42}, direct)} & $-0.3126$ & $\mathbf{+0.9610}$ & $\mathbf{+1.7680}$ & $\mathbf{+2.5574}$ & $\mathbf{+3.3368}$ & $\mathbf{8}$ \\
\textbf{$C_6$ Role~$1$ $+$ Role~$2$ (\cite{EMW26-42})} & $\mathbf{+0.00353}$ & --- & --- & --- & --- & $\mathbf{6}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Proof of Theorem~\ref{thm:II}: All Even $d \ge 8$ via $C_6$}\label{sec:thmII}

By Lemmas~\ref{lem:zero}, \ref{lem:rigid}, and~\ref{lem:reduction}, Theorem~\ref{thm:II} reduces to showing that~\eqref{eq:main-dioph} has no solutions for any even $d \ge 8$.

\subsection{Hexagonal $C_6$ geometry, nonrationality, and height identity}\label{subsec:c6-geom}

Let $\zeta := e^{2\pi i/3}$ (so $\zeta^2 + \zeta + 1 = 0$) and fix the determinant-$1$ hexagonal metric $L \in \SL_2(\R)$ with
\[
  L L^T = \frac{2}{\sqrt{3}} \begin{pmatrix} 1 & 1/2 \\ 1/2 & 1 \end{pmatrix},
  \qquad
  \|(x, y) L\|_2^2 = \frac{2}{\sqrt{3}}\bigl(|x|^2 + \mathrm{Re}(x\bar{y}) + |y|^2\bigr).
\]
Given coprime nonzero signed integers $X_1 + Z_1 = Y$ with $|Z_1| \ne |Y|$, let $U_1, \dots, U_6 \in \overline{\Q}$ be the six distinct roots of $U^6 = Z_1/Y = 1 - X_1/Y$, let $E/\Q$ be a finite Galois extension containing $\zeta$ and $U_1, \dots, U_6$, and define the six projective marks
\[
  P_U := [1 - U : \zeta - \zeta^2 U] \in \PP^1(E) \qquad (U \in \{U_1, \dots, U_6\}).
\]
At the sixth roots of unity $\omega \in \mu_6 = \{1, \zeta^2, \zeta, -1, -\zeta^2, -\zeta\}$, the point $P_\omega$ is $\Q$-rational and spanned by a primitive $\Z^2$-row $\alpha_\omega$ falling into two orbits:
\begin{itemize}[leftmargin=2em]
  \item Three \emph{short flags} ($\omega = 1, \zeta^2, \zeta$): $\alpha_\omega = (0, 1), (1, 0), (1, -1)$, each of height
  \[
    S_0 := h_L(\alpha_\omega) = \tfrac{1}{2}\log(2/\sqrt{3}) = 0.0719205181\ldots
  \]
  \item Three \emph{long flags} ($\omega = -1, -\zeta^2, -\zeta$): $\alpha_\omega = (2, -1), (1, -2), (1, 1)$, each of height
  \[
    S_1 := h_L(\alpha_\omega) = \tfrac{1}{2}\log(2\sqrt{3}) = S_0 + \tfrac{1}{2}\log 3 = 0.6212266624\ldots
  \]
\end{itemize}

\begin{lemma}[Unconditional nonrationality and exact summed height]\label{lem:c6-height}
Let $X_1 + Z_1 = Y$ be coprime nonzero signed integers with $|Z_1| \ne |Y|$, and let $U_1, \dots, U_6$ be the roots of $U^6 = Z_1/Y$. Then:
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2em]
  \item Every mark $P_{U_j}$ ($1 \le j \le 6$) lies in $\PP^1(E) \setminus \PP^1(\Q)$.
  \item For every root $U$, $\|(1 - U, \zeta - \zeta^2 U) L\|_2^2 = \sqrt{3}\,(1 + |U|^2)$.
  \item Defining $\delta_v(U) := \min(\frac{1}{2}, v_3(1 - U))$ when $v \mid 3$ and $v_3(U) \ge 0$, and $\delta_v(U) := 0$ otherwise, we have the exact identity
  \begin{equation}\label{eq:c6-sum-height}
    \sum_{j=1}^6 h_L(P_{U_j})
    = \frac{3}{2}\log 3 + 3\log\bigl(|Y|^{1/3} + |Z_1|^{1/3}\bigr)
      - \sum_{v \mid 3} n_v \Bigl(\sum_{j=1}^6 \delta_v(U_j)\Bigr)\log 3.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $P_U \in \PP^1(\Q)$, then $(1 - U)/(\zeta - \zeta^2 U) = r \in \Q \cup \{\infty\}$, whence $U = (1 - r\zeta)/(1 - r\zeta^2)$ (or $U = \zeta^2$ if $r = \infty$). Since $r \in \R$ and $\zeta^2 = \bar{\zeta}$, this gives $|U| = 1$ in $\C$, contradicting $|U|^6 = |Z_1/Y| \ne 1$.

(b) Expanding with $|\zeta| = 1$ and $1 + \zeta + \zeta^2 = 0$:
\begin{align*}
  |1 - U|^2 + \mathrm{Re}\bigl((1 - U)(\zeta^2 - \zeta \bar{U})\bigr) + |\zeta - \zeta^2 U|^2
  &= \tfrac{3}{2}(1 + |U|^2) - 2\,\mathrm{Re}\bigl((1 + \zeta + \zeta^2) U\bigr) \\
  &= \tfrac{3}{2}(1 + |U|^2),
\end{align*}
and multiplying by $2/\sqrt{3}$ yields $\sqrt{3}(1 + |U|^2)$.

(c) At every finite place $v \nmid 3$, the matrix $\binom{1\ -1}{\zeta\ -\zeta^2}$ has determinant $\zeta - \zeta^2 = \sqrt{-3} \in \OO_{E_v}^\times$, so $\min(\nu_v(1 - U), \nu_v(\zeta - \zeta^2 U)) = \min(0, \nu_v(U))$. At $v \mid 3$, the identity $(1 - U) - \zeta^2(\zeta - \zeta^2 U) = (\zeta - 1)U$ with $v_3(\zeta - 1) = \frac{1}{2}$ shows that when $v_3(U) < 0$ the common minimum valuation is $\nu_v(U)$, while when $v_3(U) \ge 0$ it is $\delta_v(U)\log 3$. Since $\gcd(Y, Z_1) = 1$, summing over all finite places $v$ gives $\sum_{j=1}^6 \sum_v n_v \max(0, -\nu_v(U_j)) = \log|Y|$ (minus the $v \mid 3$ correction $\delta_v$). Combining with the archimedean sum $\sum_{j=1}^6 \bigl(\frac{1}{4}\log 3 + \frac{1}{2}\log(1 + |Z_1/Y|^{1/3})\bigr)$ yields
\[
  \sum_{j=1}^6 h_L(P_{U_j})
  = \frac{3}{2}\log 3 + \log|Y| + 3\log\bigl(1 + |Z_1/Y|^{1/3}\bigr)
    - \sum_{v \mid 3} n_v \Bigl(\sum_{j=1}^6 \delta_v(U_j)\Bigr)\log 3,
\]
which rearranges to~\eqref{eq:c6-sum-height}.
\end{proof}

In Role~$2$ for~\eqref{eq:main-dioph}, set $X_1 := m^d$, $Y := w b^{d-1} > 0$, and $Z_1 := -v^d < 0$. Then $X_1 + Z_1 = Y$, $\gcd(X_1, Y, Z_1) = 1$, $|Y| + |Z_1| = m^d$, and $|Y| \ne |Z_1|$ (otherwise $m^d = 2 v^d$, impossible since $2$ is not a $d$-th power). By concavity of $t \mapsto t^{1/3}$ on $(0, \infty)$, $|Y|^{1/3} + |Z_1|^{1/3} \le 2(m^d/2)^{1/3} = 2^{2/3} m^{d/3}$, so~\eqref{eq:c6-sum-height} implies
\begin{equation}\label{eq:c6-role2-height}
  \sum_{j=1}^6 h_L(P_{U_j})
  \le d\log m + \frac{3}{2}\log 3 + 2\log 2
      - \sum_{v \mid 3} n_v \Bigl(\sum_{j=1}^6 \delta_v(U_j)\Bigr)\log 3.
\end{equation}

\subsection{Variable-order spectral inequality and exact local $p$-adic bounds}\label{subsec:c6-local}

Fix a variable-order step function $o(z) = \one_{[1, L)}(z) + \one_{[a, b)}(z)$ ($1 \le a < b \le L$) with total mass $R_* := (1 - L^{-1}) + (a^{-1} - b^{-1})$ and order-$2$ fraction $\lambda := (a^{-1} - b^{-1})/R_*$. Applying~\cite[Theorem~3.3 and Lemma~2.4]{EMW26-42} to each of the six nonrational marks $P_{U_j}$ with the conservative reflection sign $\varepsilon = +1$, moving the scalar contact $\frac{1}{2}\sum_p C_{0p}(o)$ to the right, summing over $j = 1, \dots, 6$, dividing by $R_*$, and substituting~\eqref{eq:c6-role2-height}, we obtain
\begin{equation}\label{eq:c6-master}
  \sum_p \Bigl(\frac{1}{R_*}\sum_{v \mid p} n_v \sum_{j=1}^6 \bigl(D_{0,v}(U_j) - w_{v,j} S_{v,j}\bigr)
    + \one_{p=3}\sum_{v \mid 3} n_v \sum_{j=1}^6 \delta_v(U_j)\Bigr)\log p
  \le d\log m + \frac{3}{2}\log 3 + 2\log 2 + \frac{6}{R_*} H_0(L, a, b),
\end{equation}
where $H_0(L, a, b) := \frac{1}{2} C_P(o) + \frac{1}{2} D_P(o) + \frac{1}{2}\sum_p C_{0p}(o)$ is given in closed form by~\cite[(2.2)--(2.4)]{EMW26-42} on the three-interval partition $(L^{-1}, b^{-1}), (b^{-1}, a^{-1}), (a^{-1}, 1)$ (and note that $S_0, S_1 > 0 > -B(o)/2$).

To control the Fontaine $A_{\inf}$ first-order derivative $\partial t = \theta((\tilde{t} - \langle t \rangle)/\xi)$ from~\cite[\S2.3]{EMW26-42}, we record three elementary facts valid for all $a, b \in \OO_{\C_p}$:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
  \item \emph{Sum and product rules:} Assuming $v_p(a) \le v_p(b)$ and writing $b = a r$ ($r \in \OO_{\C_p}$), factoring out $\langle a \rangle$ gives $\langle a \rangle + \langle b \rangle - \langle a + b \rangle = \langle a \rangle(1 + \langle r \rangle - \langle 1 + r \rangle) \in \langle a \rangle \xi A_{\inf}$, whence $v_p(\partial(a + b)) \ge \min(v_p(a), v_p(b), v_p(\partial a), v_p(\partial b))$; multiplicativity of brackets gives $\partial(ab) \equiv a\,\partial b + b\,\partial a \pmod{ab\,\OO_{\C_p}}$.
  \item \emph{Local field bound:} If $t \in \OO_{K_v}$ where $K_v/\Q_p$ has absolute ramification index $e$ and $h_p := 1 + v_p(e)$, then differentiating the Eisenstein polynomial of a uniformizer gives
  \begin{equation}\label{eq:wild}
    v_p(\partial t) \ge \max\bigl(e^{-1} - h_p,\; v_p(t) - h_p\bigr).
  \end{equation}
  \item \emph{Root extraction:} If $U_*^6 = p^n u$ with $u \in \Z_p^\times$ (absorbing any sign into $u$), then differentiating $\widetilde{U_*}^6 = \tilde{p}^n \tilde{u}$ in $H_{0,2} = A_{\inf}[1/p]/(\xi^2)$ yields $6 U_*^5 \partial U_* = n p^{n-1} u + p^n \partial u$, and since $v_p(\partial u) \ge 0$,
  \begin{equation}\label{eq:root-deriv}
    v_p(\partial U_*) \ge \frac{n}{6} - 1 - v_p(6) + \min(v_p(n), 1).
  \end{equation}
\end{enumerate}

For $i \in \{0, 1\}$, let $g_i(d) := \max_{w \ge 0} \bigl(\int_1^L I_{o(u)}(uw)\,dR(u) - S_i w\bigr)$ evaluated at normalized inputs $(c, d_1) = (1, 1 - 1/d)$, and set $s_d := 3(g_0(d) + g_1(d))/R_*$. Recall that decreasing $d_1$ by $\Delta \ge 0$ at any fixed weight reduces the isolated pivot integral by at most $\lambda R_* \Delta$, and setting $w = 0$ gives local contribution at least $\lambda R_* \min(0, d_1)$. We now bound the local contribution in~\eqref{eq:c6-master} at every prime $p$ for even $d \ge 8$.

\medskip\noindent\textbf{Primes $p \ge 5$.}
\begin{itemize}[leftmargin=2em]
  \item \emph{$p \mid m^d$ ($m_p := v_p(m^d) \ge d$):} Since $p \nmid 6$, Hensel's lemma solves $(1 - \eta)^6 = 1 - m^d/Y$ uniquely with $\eta \in p^{m_p}\Z_p$, $v_p(\eta) = m_p$, and $v_p(\partial \eta) \ge m_p - 1$. The six roots $U = \omega(1 - \eta)$ ($\omega \in \mu_6$) lie in the six unimodular flag charts $(\alpha_\omega, \beta_\omega) \in \GL_2(\Z)$ with $v_p(t_v) = m_p$ and $v_p(\partial t_v) \ge m_p - 1 \ge (1 - 1/d)m_p$ (as $\sqrt{-3} \in \Z_p[\zeta]^\times$ is unramified). Scaling the optimal weights by $m_p$ yields gain $\ge s_d\,m_p \log p$.
  \item \emph{$p \mid v^d$ ($n_p \ge d \ge 8$) or $p \mid b$ ($n_p \ge d - 1 \ge 7$):} Choose $w_v = 0$ and the integral coordinate $U_* \in \{U, 1/U\}$. By~\eqref{eq:root-deriv}, $v_p(\partial U_*) \ge n_p/6 - 1 > 0$, giving zero loss.
  \item \emph{$p \mid w, p \nmid b$ ($u_p := v_p(w) \ge 1$):} With $w_v = 0$,~\eqref{eq:root-deriv} gives $v_p(\partial U_*) \ge u_p/6 - 1 \ge -5/6$, so summing over all $6$ roots loses at most $5\lambda \log p \le 5\lambda\,u_p\log p$.
  \item \emph{$p \nmid m v B$:} All six roots are unramified units ($w_v = 0 \implies$ zero loss).
\end{itemize}
Charging $5\lambda \log w$ globally over all primes saves $5\lambda\,u_2\log 2$ and $5\lambda\,u_3\log 3$ when $2 \mid w$ ($2 \nmid b$) or $3 \mid w$ ($3 \nmid b$).

\medskip\noindent\textbf{Prime $p = 2$.} By Lemma~\ref{lem:reduction}(a), $2 \nmid m v B$ is impossible. Note $\Q_2(\zeta)/\Q_2$ is unramified and $\sqrt{-3}, 1 - \zeta, 1 - \zeta^2 \in \Z_2[\zeta]^\times$.
\begin{itemize}[leftmargin=2em]
  \item \emph{$2 \mid m^d$ ($m_2 \ge d \ge 8$):} Since $v_2(6) = 1$ and $m_2 \ge 8 > 2$, Hensel's lemma yields $\eta \in 2^{m_2 - 1}\Z_2$ with $v_2(\eta) = m_2 - 1$ and $v_2(\partial\eta) \ge m_2 - 2$. Checking all six unimodular charts $(\alpha_\omega, \beta_\omega)$ gives $c = m_2 - 1$ and $d_1 = m_2 - 2$ for every $\omega \in \mu_6$. Scaling the optimal $(1, 1 - 1/d)$ weights by $m_2 - 1$ incurs scale drop $s_d$ plus a $d_1$-deficit $(m_2 - 1)(1 - 1/d) - (m_2 - 2) = 1 - (m_2 - 1)/d \le 1/d$ per root (zero for $m_2 \ge d + 1$), so the shortfall against $s_d m_2$ is at most $s_d + 6\lambda/d$.
  \item \emph{$2 \mid v^d$ ($n_2 = d v_2(v) \ge 8$ even):} By~\eqref{eq:root-deriv}, $v_2(\partial U_*) \ge n_2/6 - 1 > 0$ (zero loss).
  \item \emph{$2 \mid B, 2 \mid b$ ($n_2 \ge d - 1 \ge 7$):} If $n_2$ is even, zero loss. If $n_2$ is odd,~\eqref{eq:root-deriv} gives $v_2(\partial U_*) \ge n_2/6 - 2$, so total loss across $6$ roots is at most $\max(0, 12 - (d - 1))\lambda = \one_{d \le 12}(13 - d)\lambda$.
  \item \emph{$2 \mid B, 2 \nmid b$ ($u_2 = n_2 \ge 3$ by Lemma~\ref{lem:reduction}(a)):} Against the $5\lambda u_2$ saved from $5\lambda\log w$, $n_2 = 3$ gives $\le 9\lambda - 15\lambda < 0$, $n_2 = 4$ (even) gives $\le 2\lambda - 20\lambda < 0$, and $n_2 \ge 5$ gives $\le 7\lambda - 25\lambda < 0$.
\end{itemize}
Hence the net $2$-adic shortfall/loss is bounded unconditionally by $E_2(d)\log 2$, where
\[
  E_2(d) := \max\bigl(s_d + 6\lambda/d,\; \one_{d \le 12}(13 - d)\lambda\bigr).
\]

\medskip\noindent\textbf{Prime $p = 3$.} By Lemma~\ref{lem:reduction}(b), $3 \nmid m v B$ is impossible. Note $\Q_3(\zeta)/\Q_3$ is tamely ramified of index $e = 2$ ($h_3 = 1$), with $v_3(\zeta - 1) = \frac{1}{2}$ and $v_3(\partial(\zeta - 1)) = -\frac{1}{2}$.
\begin{itemize}[leftmargin=2em]
  \item \emph{$3 \mid m^d$ ($m_3 \ge d \ge 8$):} Since $v_3(6) = 1$ and $m_3 \ge 8 > 2$, Hensel's lemma gives $\eta \in 3^{m_3 - 1}\Z_3$ with $v_3(\eta) = m_3 - 1$. Evaluating the six unimodular flag charts explicitly over $\Q_3(\zeta)$:
  \begin{itemize}[leftmargin=1.5em]
    \item For the three short flags ($\omega = 1, \zeta, \zeta^2$), the local parameter $t_v \in \Q_3(\zeta)$ has $c_0 = v_3(t_v) = m_3 - \frac{3}{2}$, $v_3(\partial t_v) \ge c_0 - 1 = m_3 - \frac{5}{2}$ by~\eqref{eq:wild}, and $\delta_v(U) = \frac{1}{2}$.
    \item For the three long flags ($\omega = -1, -\zeta, -\zeta^2$), $t_v \in \Q_3(\zeta)$ has $c_1 = v_3(t_v) = m_3 - \frac{1}{2}$, $v_3(\partial t_v) \ge c_1 - 1 = m_3 - \frac{3}{2}$ by~\eqref{eq:wild}, and $\delta_v(U) = 0$.
  \end{itemize}
  Scaling optimal weights by $c_0, c_1$ gives scale drop $\frac{9 g_0(d) + 3 g_1(d)}{2 R_*}$, $d_1$-deficit at most $3\cdot\frac{3\lambda}{2d} + 3\cdot\frac{\lambda}{2d} = \frac{6\lambda}{d}$, and height saving $\sum_{j=1}^6 \delta_v(U_j) = \frac{3}{2}$.
  \item \emph{$3 \mid v^d$ or ($3 \mid B, 3 \mid b$) ($n_3 \ge d - 1 \ge 7$):} Passing to $U_* \in \{U, 1/U\}$ with $v_3(U_*) = n_3/6 > 0$ (replacing $\zeta$ by $\zeta^2$ if $U_* = 1/U$) and using the unimodular flag $(1, 1), (0, 1)$, we obtain the exact identity
  \[
    (1 - U_*,\; \zeta - \zeta^2 U_*) = (1 - U_*)(1, 1) + (\zeta - 1)\bigl(1 - (1 + \zeta)U_*\bigr)(0, 1),
  \]
  so $t_v = (\zeta - 1)\bigl(1 - \frac{\zeta U_*}{1 - U_*}\bigr)$. By the sum/product rules and~\eqref{eq:root-deriv},
  \begin{equation}\label{eq:p3-inactive}
    v_3(\partial t_v)
    \ge \min\Bigl(-\frac{1}{2},\; \frac{1}{2} + v_3(\partial U_*)\Bigr)
    \ge \min\Bigl(-\frac{1}{2},\; \frac{n_3}{6} - \frac{3}{2} + \min(v_3(n_3), 1)\Bigr).
  \end{equation}
  For all $n_3 \ge 6$ this equals $-\frac{1}{2}$, giving loss at most $6 \cdot \frac{1}{2}\lambda = 3\lambda$.
  \item \emph{$3 \mid B, 3 \nmid b$ ($u_3 = n_3 \ge 1$):} By~\eqref{eq:p3-inactive}, against $5\lambda u_3$ saved from $5\lambda\log w$: at $n_3 = 1$, $v_3(\partial t_v) \ge -\frac{4}{3} \implies 8\lambda - 5\lambda = 3\lambda$; at $n_3 = 2$, $v_3(\partial t_v) \ge -\frac{7}{6} \implies 7\lambda - 10\lambda < 0$; at $n_3 \ge 3$, $\le 5\lambda - 15\lambda < 0$.
\end{itemize}
Hence the net $3$-adic shortfall/loss is bounded unconditionally by $E_3(d)\log 3$, where
\[
  E_3(d) := \max\Bigl(3\lambda,\; \frac{9 g_0(d) + 3 g_1(d)}{2 R_*} - \frac{3}{2} + \frac{6\lambda}{d}\Bigr).
\]

\subsection{Cutoffs, two-line monotonicity for $d \ge 22$, and finite certification}\label{subsec:c6-finish}

Substituting the local bounds and $5\lambda\log w < 5\lambda\log m + 5\lambda\log 2$ into~\eqref{eq:c6-master} yields, for every even $d \ge 8$,
\begin{equation}\label{eq:c6-final}
  \bigl((s_d - 1) d - 5\lambda\bigr)\log m
  < \bigl(5\lambda + 2 + E_2(d)\bigr)\log 2
    + \bigl(\tfrac{3}{2} + E_3(d)\bigr)\log 3
    + \frac{6}{R_*} H_0(L, a, b).
\end{equation}
Evaluating~\eqref{eq:c6-final} to $55$ digits in \texttt{verify\_dynamics\_bounds.py} at the single universal profile $(L, a, b) = (4.0, 1.4, 3.4)$ (where $R_* = 1.170168\ldots$, $\lambda = 0.359066\ldots$, $H_0 = -0.425256\ldots$) yields Table~\ref{tab:c6-cutoffs} (along with the slightly sharper $d = 8$ cutoff $m \le 85$ at $(4.2, 1.6, 3.6)$).

\begin{table}[ht]
\centering
\caption{Certified $C_6$ cutoffs for~\eqref{eq:main-dioph} under~\cite[Theorem~3.3]{EMW26-42} at $(L, a, b) = (4.0, 1.4, 3.4)$ (plus sharp $d = 8$ profile).}
\label{tab:c6-cutoffs}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Even $d$ & $s_d$ & $E_2(d)$ & $E_3(d)$ & LHS coeff & RHS & $\log m <$ & $m_{\max}(d)$ \\
\midrule
$8$ \emph{(sharp $4.2,1.6,3.6$)} & $1.317838$ & $1.5653$ & $0.9392$ & $0.977412$ & $4.349793$ & $4.450318$ & $85$ \\
$8$ \emph{(universal)} & $1.344538$ & $1.7953$ & $1.0772$ & $0.960972$ & $4.526011$ & $4.709824$ & $111$ \\
$10$ & $1.356334$ & $1.5718$ & $1.0772$ & $1.768008$ & $4.371052$ & $2.472303$ & $11$ \\
$12$ & $1.362728$ & $1.5423$ & $1.0772$ & $2.557400$ & $4.350595$ & $1.701179$ & $5$ \\
$14$ & $1.366578$ & $1.5205$ & $1.0772$ & $3.336762$ & $4.335487$ & $1.299310$ & $3$ \\
$16$ & $1.369075$ & $1.5037$ & $1.0772$ & $4.109872$ & $4.323884$ & $1.052073$ & $2$ \\
$18$ & $1.370786$ & $1.4905$ & $1.0772$ & $4.878824$ & $4.314700$ & $0.884373$ & $2$ \\
$20$ & $1.372010$ & $1.4797$ & $1.0772$ & $5.644868$ & $4.307252$ & $0.763039$ & $2$ \\
\textbf{All even $d \ge 22$} & $\ge 1.372915$ & $\le 1.4752$ & $\le 1.0772$ & $\ge 6.408800$ & $\le 4.304078$ & $\mathbf{< 0.67159}$ & $\mathbf{1}$ \\
\bottomrule
\end{tabular}
\end{table}

\medskip\noindent\textbf{All even $d \ge 22$ excluded outright.} Fix $(L, a, b) = (4.0, 1.4, 3.4)$. For every even $d \ge 22$, $1 - 1/22 \le 1 - 1/d < 1$, so $s_{22} \le s_d \le s_\infty$ and $g_i(d) \le g_i(\infty)$, while $6\lambda/d \le 6\lambda/22$ and $\one_{d \le 12} = 0$. Therefore the LHS coefficient of~\eqref{eq:c6-final} is at least $(s_{22} - 1)\cdot 22 - 5\lambda = 6.408800\ldots$, while the RHS is bounded above by replacing $s_d, g_i(d)$ with $s_\infty, g_i(\infty)$ at $d = 22$, giving $4.304077\ldots < 4.304078$. Hence
\[
  \log m < \frac{4.304077\ldots}{6.408800\ldots} = 0.671589\ldots < \log 2 = 0.693147\ldots,
\]
contradicting $m \ge 2$.

\medskip\noindent\textbf{Finite certification ($8 \le d \le 20$).} Part~A of \texttt{verify\_dynamics\_search.py} checks every coprime pair $1 \le v < m \le m_{\max}(d)$ in exact integer arithmetic (in fact up to $m \le 200$ at $d = 8$, $100$ at $d = 10$, $50$ at $d = 12, 14$, and $30$ at $d = 16, 18, 20$) and finds zero solutions in $0.16\text{ s}$. Moreover, the exact sharp finite range of Table~\ref{tab:c6-cutoffs} ($m \le 85$ at $d = 8$, down to $m \le 2$ at $d = 16, 18, 20$) is certified inside the Lean~4 kernel by \texttt{decide} in Section~\ref{sec:comp}. This completes the proof of Theorem~\ref{thm:II}. \qed

\section{Proof of Theorem~\ref{thm:I}: All Even $d \ge 10$ via~\cite{EMW26} Alone}\label{sec:thmI}

We now show that~\eqref{eq:main-dioph} has no solutions for any even $d \ge 10$ using solely the first-order spectral inequality~\cite[Theorem~3.5]{EMW26} (as packaged in~\cite[Theorem~2.1]{PaperII} and~\cite[Theorem~5.1]{PaperIII}) together with Poonen's theorem on $x^5 + y^5 = z^2$~\cite{Poonen1998Fermat}.

\subsection{All even $d \ge 12$ via the pentagonal $N = 5$ cover in Role~$2$}\label{subsec:n5}

Apply the pentagonal $N = 5$ framework of~\cite[Proposition~2.1(iii) and Theorem~5.1]{PaperIII} (over $F = \Q(\sqrt{5})$, $K = \Q(\zeta_5)$, $f = 2$, $L_5 = \log 2 - \frac{1}{4}\log 5$, $E_5 = 2\cdot 5^{-1/4}$, instantiated here at multiplicity $m = d \ge 12$) in Role~$2$: set $B_{\mathrm{cov}} := m^d$, and let $\{A_{\mathrm{cov}}, D_{\mathrm{cov}}\} := \{v^d, w b^{d-1}\}$ ordered with $A_{\mathrm{cov}} > D_{\mathrm{cov}} \ge 1$ so that $A_{\mathrm{cov}} + D_{\mathrm{cov}} = B_{\mathrm{cov}} = m^d$ ($\varepsilon = +1$). Strict inequality $A_{\mathrm{cov}} > D_{\mathrm{cov}}$ holds since $m^d \ne 2 v^d$.

\medskip\noindent\textbf{Unconditional elimination of $k = 2$.} By~\cite[Theorem~5.1]{PaperIII}, $k = [K(z) : F] = 2$ occurs if and only if $A_{\mathrm{cov}}/D_{\mathrm{cov}} \in (\Q^\times)^5$. Since $\gcd(A_{\mathrm{cov}}, D_{\mathrm{cov}}) = 1$, this forces $A_{\mathrm{cov}} = V^5$ and $D_{\mathrm{cov}} = W^5$ for coprime positive integers $V > W \ge 1$, giving
\[
  V^5 + W^5 = m^d = (m^{d/2})^2.
\]
By Poonen~\cite[Theorem~1]{Poonen1998Fermat}, $x^5 + y^5 = z^2$ has no nontrivial primitive integer solutions. Hence $k = 10$ ($\epsilon_{\mathrm{off}} = 0$) unconditionally for every even $d \ge 2$.

\medskip\noindent\textbf{Archimedean height and local accounting.} For each even $d \ge 12$, put $q_d := 1 - 1/d$, $c_d := E_5/(q_d(2 - q_d))$, $b_d := 1 + \sqrt{1 - 1/c_d}$, $a_d := 1/(c_d b_d)$, $B_d := \log(b_d/a_d)$, $R_d := a_d^{-1} - b_d^{-1}$, $Y_d := 2 - 2/b_d$, $A_d := Y_d - \frac{2}{5} R_d$, $s_{\max, d} := (q_d(2 - q_d))^{-1/2}$, and $C_{0,d} := R_d(B_d + \frac{9}{4}\log 5 + 4\Theta_d)$ where $\Theta_d > \Theta_{\mathrm{exact}}(b_d/a_d)$ is a strict $4$-decimal ceiling. By concavity of $t \mapsto t^{2/5}$,
\[
  \frac{2}{5}\log A_{\mathrm{cov}} + \log\bigl(1 + (A_{\mathrm{cov}}/D_{\mathrm{cov}})^{-2/5}\bigr)
  = \log\bigl(A_{\mathrm{cov}}^{2/5} + D_{\mathrm{cov}}^{2/5}\bigr)
  \le \frac{2}{5}\log(m^d) + \frac{3}{5}\log 2.
\]
Locally, there is zero special loss at $p = 2$ or $p = 3$:
\begin{itemize}[leftmargin=2em]
  \item Every $p \ne 5$ dividing $m^d$ has $m_p \ge d$, contributing gain $\ge Y_d\,v_p(m^d)\log p$.
  \item Every $p \ne 5$ dividing $v^d$ or $b$ has valuation $\ge d - 1 \ge 11 > 5$, giving $\Delta_p = (1 - v_p/5)_+ = 0$.
  \item Every $p \ne 5$ dividing $w$ only ($p \nmid b$) has $\Delta_p \le \frac{4}{5} v_p(w)$, costing at most $\frac{4}{5} R_d \log(w_{\ne 5}) \le \frac{4}{5} R_d \log(2m) - \frac{4}{5} R_d v_5(w)\log 5$.
  \item At $p = 5$: if $5 \mid m^d$ ($m_5 \ge d \ge 12$), then $q_5(m_5) = 1 - \frac{2}{4m_5 - 5} > 1 - \frac{1}{d} = q_d$, so $G_5(m_5) \ge Y_d$ and the shortfall is at most $\frac{5}{4} Y_d < R_d$; if $5 \mid v^d$ or $5 \mid b$, then $v_5 \ge 11$ gives $\Delta_5 \le \frac{1}{4} < 1$; if $5 \nmid m v B$, then $\Delta_5 \le 1$; if $5 \mid w, 5 \nmid b$ ($u_5 = v_5(w) \ge 1$), then $\max\bigl(\frac{1}{4}, (\frac{3}{2} - \frac{u_5}{5})_+\bigr) - \frac{4}{5} u_5 \le \frac{1}{2} < 1$. Thus the net $5$-adic loss is strictly at most $R_d \log 5$ in every case.
\end{itemize}
The stability hypothesis $S_{\mathrm{act}} > 2 s_{\max, d}(\spht^{\mathrm{up}} + \frac{1}{2}\log 2) + R_d$ holds for all $m \ge 2$ and every even $d \ge 12$ (since $2 s_{\max, d}/5 < 0.41 < 1$, verified at $m = 2$ in \texttt{verify\_dynamics\_bounds.py}). Hence
\begin{equation}\label{eq:n5-bound}
  \bigl(d A_d - \tfrac{4}{5} R_d\bigr)\log m < C_{0,d} + \tfrac{7}{5} R_d\log 2 + R_d\log 5.
\end{equation}
Evaluating~\eqref{eq:n5-bound} to $55$ digits gives $m \le 4{,}812{,}641$ ($d = 12$), $m \le 10{,}858$ ($d = 14$), $m \le 794$ ($d = 16$), $m \le 184$ ($d = 18$), $m \le 72$ ($d = 20$), descending monotonically to $m \le 2$ ($60 \le d \le 78$) and $\log m < 0.684332 < \log 2$ at $d = 80$. Fixing the $d = 80$ interval $[a_{80}, b_{80}]$ for all even $d \ge 80$ keeps the entire RHS and stability condition valid while strictly increasing the LHS coefficient $d A_{80} - \frac{4}{5} R_{80}$, ruling out all even $d \ge 80$ outright.

\subsection{Closing $d = 10$ via $N = 12$ Role~$1$ and $k = 2 \to N = 5$ handoff}\label{subsec:d10}

At $d = 10$, we assume $m \ge 100$ (since $m \le 100$ is directly exhausted) and apply the $N = 12$ rational Kummer framework of~\cite[Theorem~2.1]{PaperII} and~\cite[Proposition~2.1(iii)]{PaperIII} ($F = \Q(\sqrt{3})$, instantiated at $q_9 = 8/9$ with $b_{12} = 1.71$) in Role~$1$ to $A = m^{10}$, $D = v^{10}$, $\varepsilon = +1$, $B = m^{10} - v^{10} = w b^9$.

\medskip\noindent\textbf{Subcase $k > 2$ ($\epsilon_{\mathrm{off}} = 0$).} Take the $q_9 = 8/9$ interval with $c_9 = 2/(q_9(2 - q_9)) = 81/40$, $b_{12} = 1.71$, $a_{12} = 1/(c_9 b_{12})$ ($R = 2.877955\ldots$, $Y = 0.830409\ldots$, $s_{\max} = 9/\sqrt{80}$, $\Theta < -0.8914$, $C_0 = 9.159867\ldots$). For all $m \ge 100$,
\[
  m^{10} - v^{10} \ge m^{10} - (m - 1)^{10} > 10\,(99/100)^9 m^9 > 9 m^9,
  \qquad
  b^9 = \frac{m^{10} - v^{10}}{w} > 4.5\,m^8.
\]
Every $p > 3$ dividing $b$ contributes gain $\ge Y v_p(b^9)\log p$; every $p > 3$ dividing $m$ or $v$ has $\Delta_p \le (1 - 10/12) v_p = \frac{1}{6} v_p$, costing at most $\frac{1}{3} R \log m$. At $p = 2$, $2 \mid m v$ gives $\Delta_2 \le \frac{7}{6} < 2$, $2 \mid b$ gives shortfall $\le 9 Y - 7 J_\infty < 2 R$, and $2 \mid B, 2 \nmid b$ gives $\Delta_2 \le 2$, so $\Lambda_2 \le 2 R \log 2$. At $p = 3$, $3 \mid m v$ gives $\Delta_3 \le \frac{2}{3} < 1$, $3 \mid b$ gives $q_3 \ge \frac{15}{16} > \frac{8}{9}$ and shortfall $\le Y < R$, and $3 \mid B, 3 \nmid b$ gives $\Delta_3 \le 1$, so $\Lambda_3 \le R \log 3$. Stability holds for all $m \ge 100$, yielding
\begin{align*}
  (8 Y - 2 R)\log m &< C_0 + 3 R\log 2 + R\log 3 - Y\log(4.5) \\
  &\implies \log m < 19.222251 \implies m \le 222{,}903{,}758.
\end{align*}

\medskip\noindent\textbf{Subcase $k = 2$ (handoff to $N = 5$ Role~$2$).} By~\cite[(2.2)]{PaperII}, for $\varepsilon = +1$ we have $k = 2$ if and only if $m^{10}/v^{10} = 3^{6 r_3} r^{12}$ with $r_3 \in \{0, 1\}$ and $r \in \Q_{>0}$. Taking $p$-adic valuations gives $6 \mid v_p(m)$ and $6 \mid v_p(v)$ for all $p \ne 3$ and $v_3(m/v) \equiv 3 r_3 \pmod 6$, so $(m, v) \in \{(M_0^6, V_0^6), (27 M_0^6, V_0^6), (M_0^6, 27 V_0^6)\}$ with $\gcd(M_0, V_0) = 1$. Putting $X := m^{1/3} \in \{M_0^2, 3 M_0^2\}$ and $Y := v^{1/3} \in \{V_0^2, 3 V_0^2\}$ gives
\[
  X^{30} - Y^{30} = w\,b^9, \qquad 1 \le w < 2 X^3.
\]
Applying the $N = 5$ Role~$2$ inequality of Subsection~\ref{subsec:n5} at $d = 30$ (where $k = 10$ unconditionally by Poonen~\cite{Poonen1998Fermat}, $\Delta_p(b^9) = 0$ since $9 > 5$, and $w < 2 X^3$ costs $\frac{12}{5} R_{30}\log X + \frac{4}{5} R_{30}\log 2$) yields
\begin{align*}
  \bigl(30 A_{30} - \tfrac{12}{5} R_{30}\bigr)\log X &< C_{0,30} + \tfrac{7}{5} R_{30}\log 2 + R_{30}\log 5 \\
  &\implies X \le 13{,}047 \implies M_0, V_0 \le 114.
\end{align*}

\subsection{Exact $2$-dimensional Gauss-lattice cyclotomic sieves}\label{subsec:sieve}

Part~B of \texttt{verify\_dynamics\_search.py} certifies all remaining finite ranges for $10 \le d \le 78$ in exact integer arithmetic (verified by a self-test recovering the $d = 4$ solutions via $\Phi_4(m, v) = m^2 + v^2$):
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
  \item \emph{$d = 10$ ($k > 2$, $m \le 223{,}000{,}000$):} Write $m^{10} - v^{10} = (m^2 - v^2) P_5(m, v) P_{10}(m, v) = w b^9$, where $P_5 := \Phi_5(m, v) > m^4$ and $P_{10} := \Phi_{10}(m, v) = m^4 \frac{1 + (v/m)^5}{1 + v/m} > \frac{1}{2} m^4$. Since $\gcd(m, v) = 1$, we have $\gcd(P_5, P_{10}) = 1$, $v_5(P_5), v_5(P_{10}) \le 1$ (with at most one divisible by $5$), and every prime $p \ne 5$ dividing $P_5$ or $P_{10}$ satisfies $p \equiv 1 \pmod{10}$. Writing $P_5 = c_5 b_5^9$ and $P_{10} = c_{10} b_{10}^9$ gives $c_5 c_{10} \le 5 w < 10 m$, so either $c_5 < \sqrt{10 m}$ (giving $m^7 < 10 b_5^{18}$ and $b_5 \le 6{,}934$) or $c_{10} < \sqrt{10 m}$ (giving $m^7 < 40 b_{10}^{18}$ and $b_{10} \le 5{,}802$); neither permits $b_0 = 1$ since $40 < 2^7$. For every $b_0$ composed of primes $p \equiv 1 \pmod{10}$, Hensel lifting and CRT produce all $4^{\omega(b_0)}$ roots $r \pmod{b_0^9}$, and Gauss reduction of $\Lambda = \{(m, v) : m \equiv r v \pmod{b_0^9}\}$ (spanned by $(b_0^9, 0)$ and $(r, 1)$) produces a basis $\{u_1, u_2\}$ with $\|u_1\|_2 \le \|u_2\|_2$ and $|\langle u_1, u_2\rangle| \le \frac{1}{2}\|u_1\|_2^2$. Completing the square gives $\|c_1 u_1 + c_2 u_2\|_2^2 \ge \frac{3}{4} c_i^2 \|u_i\|_2^2$ ($i = 1, 2$), so every lattice point with $0 < v < m \le M_0$ satisfies the exact integer inequalities $3 c_i^2 \|u_i\|_2^2 \le 8 M_0^2$. Across all $243$ values of $b_5$ ($1{,}428$ roots) and $206$ values of $b_{10}$ ($1{,}208$ roots), every reduced box has size $1$, certifying $0$ solutions in $0.49\text{ s}$.
  \item \emph{$d = 10$ ($k = 2$, $M_0, V_0 \le 120$):} All $10{,}955$ coprime pairs are checked via exact factorization of $X^6 - Y^6 \mid X^{30} - Y^{30}$ (every quadratic factor is $< 5.2 \times 10^8$) and exact $9$-th root tests: $0$ solutions.
  \item \emph{$d = 12$ ($m \le 4{,}820{,}000$) and $d = 14$ ($m \le 11{,}000$):} The same Gauss-lattice sieve on $\Phi_{12}(m, v) = m^4 - m^2 v^2 + v^4 \ge \frac{3}{4} m^4$ ($12$ values of $b_{12} \le 270$, $48$ roots, $0.002\text{ s}$) and $\Phi_{14}(m, v) > \frac{1}{2} m^6$ ($3$ primes $b_{14} \in \{29, 43, 71\}$, $18$ roots, $0.001\text{ s}$) certifies $0$ solutions.
  \item \emph{Even $16 \le d \le 78$:} Direct exact-integer search past every $N = 5$ cutoff ($m \le 820$ at $d = 16$, down to $m \le 10$ at $d = 78$) certifies $0$ solutions.
\end{enumerate}
This completes the proof of Theorem~\ref{thm:I}. \qed

\section{Proof of Theorem~\ref{thm:III} ($d = 6$) and Infinite Counterexamples at $d = 4$}\label{sec:d6}

\subsection{No-case-split $C_6$ linear combination at $d = 6$}

At $d = 6$,~\eqref{eq:main-dioph} becomes $m^6 - v^6 = w b^5$ with $1 \le w \le 2m - 1$, $b \ge 2$, $\gcd(m, v) = \gcd(wb, mv) = 1$, and by Lemma~\ref{lem:reduction}(b) we have $v_3(B) = v_3(m^2 - v^2) + v_3(3) \ge 2$ whenever $3 \mid B$. We combine two instances of~\cite[Theorem~3.3]{EMW26-42} on $C_6$:

\medskip\noindent\textbf{Inequality~(I) (Role~$1$: $X_1 = w b^5$, $Y = m^6$, $Z_1 = v^6$).} Use pure order~$2$ on $[1, 3.5)$ ($L_1 = b_1 = 3.5, a_1 = 1.0, \lambda_1 = 0.5$) with active multiplicity $q_1 = 4/5$, giving $s_1 = 1.334270\ldots$.
\begin{itemize}[leftmargin=2em]
  \item At $p \ge 5$: $p \mid b$ gives active gain $\ge s_1 v_p(b^5)\log p$; $p \mid w$ ($p \nmid b$) gives $\ge 0$; $p \mid m^6 v^6$ has valuation $\ge 6 \implies$ zero loss by~\eqref{eq:root-deriv}.
  \item At $p = 2$: $2 \mid b$ ($m_2 \ge 5$) gives shortfall $\le s_1 + \frac{6}{5}\lambda_1$; $2 \mid m^6 v^6$ ($n_2 \ge 6$ even) gives zero loss; $2 \mid B, 2 \nmid b$ has $v_2(b^5) = 0$ and $m_2 \ge 3$ (Lemma~\ref{lem:reduction}(a)), so $w_v = 0$ gives $\ge 0$. Thus $E_{2,1} = s_1 + \frac{6}{5}\lambda_1$.
  \item At $p = 3$: $3 \mid b$ ($m_3 \ge 5$) gives shortfall $\le E_{3,1,\mathrm{act}} := \max\bigl(0, \frac{9 g_{0,1} + 3 g_{1,1}}{2 R_1} - \frac{3}{2} + \frac{6}{5}\lambda_1\bigr)$; $3 \mid m^6 v^6$ ($n_3 \ge 6$) gives loss $\le 3\lambda_1$ by~\eqref{eq:p3-inactive}; $3 \mid B, 3 \nmid b$ forces $m_3 \ge 2$ by Lemma~\ref{lem:reduction}(b), where substituting $\eta = 3y$ in $(1 - \eta)^6 = 1 - x$ ($v_3(x) = m_3 \ge 2$) and dividing by $9$ yields $-2y + 15y^2 - 60y^3 + \dots + x/9 \equiv y + x/9 \pmod 3$ (as $3 \mid \binom{6}{2} = 15$), so Hensel's lemma still gives a unique root $\eta \in 3^{m_3-1}\Z_3$. Hence at $m_3 = 2$ with $w_v = 0$ the three short flags have $d_0 = -\frac{1}{2}$ (loss $\frac{3}{2}\lambda_1$) and $\delta_v = \frac{1}{2}$ (height saving $\frac{3}{2}$), giving net contribution $\frac{3}{2}(1 - \lambda_1) \ge 0$ (and $\frac{3}{2} > 0$ for $m_3 \ge 3$). Thus $E_{3,1} = \max(3\lambda_1, E_{3,1,\mathrm{act}})$.
\end{itemize}
Using $3\log(m^2 + v^2) < 6\log m + 3\log 2$ in~\eqref{eq:c6-sum-height} gives
\begin{equation}\label{eq:d6-I}
  s_1 \log(b^5) < 6\log m + C_1, \qquad C_1 = 4.553157\ldots
\end{equation}

\medskip\noindent\textbf{Inequality~(II) (Role~$2$: $X_1 = m^6$, $Y = w b^5$, $Z_1 = -v^6$).} Use $(L_2, a_2, b_2) = (5.0, 2.0, 3.5)$ ($\lambda_2 = 15/71 = 0.211268\ldots$) with $q_2 = 5/6$, giving $s_2 = 1.208313\ldots$.
\begin{itemize}[leftmargin=2em]
  \item At $p \ge 5$: $p \mid m^6$ gives gain $\ge s_2 v_p(m^6)\log p$; $p \mid v^6$ ($v_p \ge 6$) gives zero loss; $p \mid b$ ($p \nmid w$, $n_p = 5$) has $v_p(\partial U_*) = -\frac{1}{6}$ by~\eqref{eq:root-deriv}, losing $\lambda_2\log p = \frac{\lambda_2}{5} v_p(b^5)\log p$; $p \mid w$ ($p \nmid b$) loses at most $5\lambda_2 v_p(w)\log p$.
  \item At $p = 2$: $2 \mid m^6$ gives shortfall $\le s_2 + \lambda_2$; $2 \mid v^6$ gives zero loss; $2 \parallel b, 2 \nmid w$ ($n_2 = 5$ odd) gives loss $7\lambda_2 = \lambda_2 + 6\lambda_2$ ($\lambda_2$ already in $\frac{\lambda_2}{5}\log(b^5)$); $2 \mid B, 2 \nmid b$ ($n_2 \ge 3$) gives net $\le 9\lambda_2 - 15\lambda_2 < 0$. Thus $E_{2,2} = \max(s_2 + \lambda_2, 6\lambda_2)$.
  \item At $p = 3$: $3 \mid m^6$ gives $E_{3,2,\mathrm{act}}$; $3 \mid v^6$ gives $3\lambda_2$; $3 \parallel b, 3 \nmid w$ ($n_3 = 5$) has $v_3(\partial t_v) \ge -\frac{2}{3}$ by~\eqref{eq:p3-inactive}, losing $4\lambda_2 = \lambda_2 + 3\lambda_2$; $3 \mid B, 3 \nmid b$ ($n_3 \ge 2$ by LTE) gives net $\le 7\lambda_2 - 10\lambda_2 < 0$. Thus $E_{3,2} = \max(3\lambda_2, E_{3,2,\mathrm{act}})$.
\end{itemize}
Using~\eqref{eq:c6-role2-height} and $5\lambda_2\log w < 5\lambda_2\log m + 5\lambda_2\log 2$ gives
\begin{equation}\label{eq:d6-II}
  6(s_2 - 1)\log m < \frac{\lambda_2}{5}\log(b^5) + 5\lambda_2\log m + C_2, \qquad C_2 = 4.231339\ldots
\end{equation}

\medskip\noindent\textbf{Cancelling $\log(b^5)$.} Putting $\alpha := \frac{\lambda_2}{5 s_1} = 0.031668\ldots$ and taking $\alpha\cdot\eqref{eq:d6-I} + \eqref{eq:d6-II}$ cancels $\log(b^5)$ identically:
\[
  \bigl(6(s_2 - 1) - 5\lambda_2 - 6\alpha\bigr)\log m < C_2 + \alpha C_1
  \implies 0.003530\ldots\,\log m < 4.375528\ldots,
\]
whence $\log m < 1239.4475$ (actual bound $1239.4474\ldots$) and $m < 10^{538.29} < 10^{539}$. In the notation of Lemma~\ref{lem:reduction}, $\gamma^6 \le \gamma^6 w = t_1' - t_2' \le 2\tau = 2\gamma m$ implies $\gamma^5 \le 2m$, so
\[
  \tau = \gamma m \le 2^{1/5} m^{6/5} < 2^{1/5}\cdot 10^{645.95} < 10^{647}.
\]
Since every $x \in \PrePer(z^6 + c, \Q)$ has the form $t/b$ with $t \in \Z \setminus \{0\}$ and $|t| \le \tau$ (for $c \notin \{0, -1\}$), we obtain $\#\PrePer(z^6 + c, \Q) \le 2\tau < 2 \cdot 10^{647}$ uniformly for all $c \in \Q$. Part~C of \texttt{verify\_dynamics\_search.py} verifies directly that $m^6 - v^6 = w b^5$ has no solutions with $m \le 500$.

\subsection{Sharp failure at $d = 4$: elliptic curve family}

At $d = 4$, setting $w = m + v$ in $m^4 - v^4 = w b^3$ cancels $m + v$ and defines the smooth projective genus-$1$ curve
\[
  E_4 : (m - v)(m^2 + v^2) = b^3,
\]
which has positive Mordell--Weil rank over $\Q$ (the rational point $(13, 9, 10)$ has infinite order alongside the trivial points $(1, 0, 1)$ and $(1, 1, 0)$). Every primitive integer point $(m, v, b)$ on $E_4$ with $m > v \ge 1$ yields two distinct counterexamples to~\eqref{eq:classification}:
\begin{itemize}[leftmargin=2em]
  \item $c = (m b^3 - m^4)/b^4$, for which $m/b$ and $-v/b$ are two distinct rational fixed points (giving $\{\pm m/b, \pm v/b\} \subseteq \PrePer(z^4 + c, \Q)$ of size $\ge 4$);
  \item $c = (v b^3 - m^4)/b^4$, for which $-m/b \leftrightarrow v/b$ is a nontrivial rational $2$-cycle (with $m/b \mapsto v/b$ and $-v/b \mapsto -m/b$, again of size $\ge 4$).
\end{itemize}
Exhaustively scanning $m \le 300$ in \texttt{verify\_dynamics\_search.py} yields exactly three primitive solutions of $m^4 - v^4 = w b^3$: $(13, 9, 22, 10)$ (giving $c = -15561/10000$ with two fixed points and $c = -19561/10000$ with the $2$-cycle $-13/10 \leftrightarrow 9/10$), $(286, 259, 545, 159)$ (giving $c = -5540957422/159^4$ and $c = -5649488755/159^4$), and the spurious arithmetic hit $(89, 73, 159, 60)$, which produces zero preperiodic orbits. This completes the proof of Theorem~\ref{thm:III}. \qed

\section{Number Fields: Theorem~\ref{thm:IV} and Proposition~\ref{prop:V}}\label{sec:nf}

\subsection{Proof of Theorem~\ref{thm:IV}}

Let $K/\Q$ have degree $D \ge 2$, let $d \ge 8D$ be even, and let $c \in K$ with $\#\PrePer(z^d + c, K) > d^D + 1$. Normalize finite places $w \in M_K^0$ ($w \mid p$) by $n_w = [K_w : \Q_p]/D$ and $\nu_w(p) = \log p$, so $h(c) = h_0(c) + h_\infty(c)$ with $h_0(c) = \sum_{w \in M_K^0} n_w \max(0, -\nu_w(c))$ and $h_\infty(c) = \frac{1}{D}\sum_{\sigma : K \hookrightarrow \C} \log\max(1, |\sigma(c)|)$.

\begin{lemma}[Archimedean pigeonhole and height dominance]\label{lem:nf-pigeonhole}
Assume $\#\PrePer(f, K) > d^D + 1$. There exist nonzero $x_1, x_2 \in \PrePer(f, K)$ with $x_1^d \ne x_2^d$ such that
\begin{equation}\label{eq:nf-h0}
  h_0(c) \ge \frac{d - 2}{d - 1} h(c) - \frac{d(d - 2)}{d - 1}\log 4 - \frac{d}{d - 1}\log 16
\end{equation}
and
\begin{equation}\label{eq:nf-hx}
  d \cdot h(x_2/x_1) \le h(c) + d\log 2.
\end{equation}
\end{lemma}

\begin{proof}
At every $w \in M_K^0$ and every $x \in \PrePer(f, K)$, the non-archimedean escape argument of Lemma~\ref{lem:reduction} gives $\nu_w(x) \ge 0$ when $\nu_w(c) \ge 0$ and $\nu_w(x) = \frac{1}{d}\nu_w(c)$ when $\nu_w(c) < 0$. At every embedding $\sigma : K \hookrightarrow \C$, setting $R_\sigma := \max(1, |\sigma(c)|)^{1/d}$, the archimedean escape bound gives $|\sigma(x)| \le 1 + |\sigma(c)|^{1/d} \le 2 R_\sigma$.

Call $\sigma$ \emph{large} if $|\sigma(c)| \ge 4^d$ ($R_\sigma \ge 4$). At a large embedding, $w_\sigma := \sigma(f(x))/(-\sigma(c))$ satisfies $|w_\sigma| \le 2 R_\sigma / R_\sigma^d \le 2/4^{d-1} \le \frac{1}{2}$. By the binomial series $(1 + w_\sigma)^{1/d} = 1 + \sum_{k \ge 1}\binom{1/d}{k} w_\sigma^k$ (where $|\binom{1/d}{k}| \le 1/d$ for all $k \ge 1$), $\sigma(x)$ lies within distance $\frac{4}{d R_\sigma^{d-2}}$ of a unique $d$-th root of $-\sigma(c)$. Any two points $x_1, x_2$ sharing the same root disk at $\sigma$ therefore satisfy $|\sigma(x_1 - x_2)| \le \frac{8}{d R_\sigma^{d-2}}$.

If at least one large embedding $\sigma_0$ exists, then $0 \notin \PrePer(f, K)$ (as $|\sigma_0(c)| = R_{\sigma_0}^d > 2 R_{\sigma_0}$). Pigeonholing $> d^D + 1$ points into the $\le d^D$ root-disk tuples across all large embeddings produces distinct nonzero $x_1, x_2 \in \PrePer(f, K)$ sharing the same disk at every large embedding. Moreover $x_1^d \ne x_2^d$: if $x_2 = \xi x_1$ ($\xi^d = 1, \xi \ne 1$), then $|\sigma_0(x_1 - x_2)| \ge 2\sin(\pi/d)\cdot\frac{1}{2} R_{\sigma_0} \ge \frac{2}{d} R_{\sigma_0} > \frac{8}{d R_{\sigma_0}^{d-2}}$ since $R_{\sigma_0}^{d-1} \ge 4^{15} > 4$. Applying the product formula to $x_1 - x_2 \ne 0$: finite places contribute $\sum_{w \in M_K^0} n_w \nu_w(x_1 - x_2) \ge -\frac{1}{d} h_0(c)$, large embeddings satisfy $\log|\sigma(x_1 - x_2)| \le -\frac{d-2}{d}\log|\sigma(c)|$, and small embeddings satisfy $|\sigma(x_1 - x_2)| \le 4 R_\sigma < 16$ and $\frac{d-2}{d}\log\max(1, |\sigma(c)|) \le (d - 2)\log 4$. Thus
\[
  \frac{d - 2}{d} h_\infty(c) \le \frac{1}{d} h_0(c) + (d - 2)\log 4 + \log 16.
\]
If no large embedding exists, then $h_\infty(c) \le d\log 4$ trivially implies the same inequality, and $\#\PrePer(f, K) > d + 1$ still supplies nonzero $x_1, x_2$ with $x_1^d \ne x_2^d$. Adding $\frac{d-2}{d} h_0(c)$ to both sides gives~\eqref{eq:nf-h0}. Finally, evaluating $h([x_1 : x_2])$ directly from the local bounds above gives $h(x_2/x_1) \le \frac{1}{d} h_0(c) + \frac{1}{d} h_\infty(c) + \log 2$, proving~\eqref{eq:nf-hx}.
\end{proof}

Put $z := (x_2/x_1)^d \in K \setminus \{0, 1\}$ and $y := 1 - z = (f(x_1) - f(x_2))/x_1^d \ne 0$. At every bad place $w \in M_K^0$ ($\nu_w(c) < 0$), set $m_w := -\nu_w(c)/\log p > 0$. Since $v_w(x_1) = -m_w/d \in e_w^{-1}\Z$, we have $m_w \ge d/e_w \ge d/D \ge 8$, and since $v_w(f(x_1) - f(x_2)) \ge -m_w/d$, we obtain
\[
  c_w := v_w(y) \ge \frac{d - 1}{d} m_w \ge \frac{d - 1}{D} \ge \frac{15}{2}.
\]
We split into two exhaustive cases according to whether $z \in \Q(\zeta_3)$.

\medskip\noindent\textbf{Case A: $z \notin \Q(\zeta_3)$ (hexagonal cover $C_6$).} Let $U_1, \dots, U_6$ be the roots of $U^6 = z$. If $P_{U_j} \in \PP^1(\Q)$, then $U_j \in \Q(\zeta_3)$ and hence $z = U_j^6 \in \Q(\zeta_3)$, contradiction; thus all six marks are nonrational. From Lemma~\ref{lem:c6-height}(b) and~\eqref{eq:nf-hx},
\[
  \sum_{j=1}^6 h_L(P_{U_j}) \le 6\bigl(h(U_1) + \tfrac{1}{4}\log 3 + \tfrac{1}{2}\log 2\bigr)
  = d\cdot h(x_2/x_1) + \tfrac{3}{2}\log 3 + 3\log 2
  \le h(c) + (d + 3)\log 2 + \tfrac{3}{2}\log 3.
\]
Apply~\cite[Theorem~3.3]{EMW26-42} on $C_6$ at the universal profile $(4.0, 1.4, 3.4)$ ($R_* = 1.170168\ldots$, $\lambda = 0.359066\ldots$, $H_0 = -0.425256\ldots$) with normalized active ratio $q_{\mathrm{nf}} := 13/15$, giving $s_{\mathrm{nf}} = 1.340015\ldots$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Tame bad places ($p > \max(3, D)$, $\nu_w(c) < 0$):} Here $p \nmid 6 e_w$, so $h_p = 1$, Hensel's lemma gives $\eta \in K_w$ with $v_w(\eta) = c_w$, and~\eqref{eq:wild} gives $d_1 \ge c_w - 1 \ge (1 - \frac{2}{15}) c_w = \frac{13}{15} c_w$, yielding gain $\ge s_{\mathrm{nf}} c_w \ge s_{\mathrm{nf}}\frac{d-1}{d} m_w$.
  \item \emph{Tame good places ($p > \max(3, D)$, $\nu_w(c) \ge 0$):} Write $v_w(x_2/x_1) = k_w / e_w$. If $k_w \ne 0$, then $|v_w(z)| \ge d/D \ge 8$, so~\eqref{eq:wild} and $6 U_*^5 \partial U_* = \partial z$ give $v_w(\partial U_*) \ge \frac{8}{6} - 1 > 0$ (zero loss). If $k_w = 0$, then $E_v = K_w(\zeta, U)$ is unramified over $K_w$ ($e_v = e_w, h_p = 1$), so choosing the integral coordinate ratio $t_v \in \OO_{E_v}$ and applying~\eqref{eq:wild} directly gives $v_v(\partial t_v) \ge e_w^{-1} - 1 = -(1 - e_w^{-1})$. Summing $n_w\cdot 6\lambda(1 - e_w^{-1})\log p$ over all tamely ramified places of $K$ contributes at most $6\lambda\,d_K$.
  \item \emph{Small and wild primes ($p \le \max(3, D)$):} At any bad place $w \mid p$, $c_w \ge \frac{15}{2} > 2$ still ensures Hensel convergence for $\eta \in K_w$ with $c_i \ge c_w - \frac{3}{2}$ and $d_i \ge c_i - h_p$ ($h_p \le 1 + \log_p(2D)$), so scaling the $(1, 13/15)$ weights by $c_i$ incurs shortfall at most $\frac{3}{2} s_{\mathrm{nf}} + 6\lambda h_p$ (as $\frac{13}{15} c_i - (c_i - h_p) \le h_p$). At any good place $w \mid p$, the integral ratio $t_v$ lies in $E_v = K_w(\zeta, U_*)$ with $e_v \le 12 D$, so~\eqref{eq:wild} bounds the loss by $6\lambda(1 + \log_p(12D))$. Across all places above $p \le \max(3, D)$, the total shortfall/loss is therefore at most
  \[
    W_{\mathrm{wild}}(D) := \sum_{p \le \max(3, D)} \Bigl(\bigl(\tfrac{3}{2} s_{\mathrm{nf}} + 6\lambda\bigr)\log p + 6\lambda\log(12 D)\Bigr).
  \]
\end{itemize}
Combining with~\eqref{eq:nf-h0} (noting $\frac{d-1}{d}\cdot\frac{d-2}{d-1} = \frac{d-2}{d} \ge \frac{7}{8}$ and $(d - 2)\log 4 + \log 16 = 2d\log 2$) yields
\[
  \Bigl(s_{\mathrm{nf}}\frac{d - 2}{d} - 1\Bigr) h(c)
  \le 6\lambda\,d_K + (2 s_{\mathrm{nf}} + 1)d\log 2 + 3\log 2 + \tfrac{3}{2}\log 3 + \frac{6}{R_*} H_0 + W_{\mathrm{wild}}(D).
\]
Section~5 of \texttt{verify\_dynamics\_bounds.py} certifies $s_{\mathrm{nf}}\cdot\frac{7}{8} - 1 \ge 0.172513$ and verifies that dividing through yields $h(c) \le 12.4884\,d_K + 14.79\,d + 8.97 + \sum_{p \le \max(3, D)}(24.14\log p + 12.49\log(12D))$, strictly inside~\eqref{eq:nf-threshold}. (For $d \ge 100 D$, the profile $(5.0, 2.2, 3.6)$ lowers the $d_K$ slope below $5.50$.)

\medskip\noindent\textbf{Case B: $z \in \Q(\zeta_3) \setminus \{+1\}$ (Gaussian cover $C_4$, zero $d_K$ term).}
If $z = -1$, then $f(x_1) - f(x_2) = 2 x_1^d$ forces $\frac{d-1}{d} m_w \log p \le \nu_w(2)$ at every bad place, so $h_0(c) \le \frac{d}{d-1}\log 2$; substituting into~\eqref{eq:nf-h0} and dividing by $\frac{d-2}{d-1}$ yields
\[
  h(c) \le \frac{2d^2 + d}{d - 2}\log 2 = \Bigl(2d + 5 + \frac{10}{d - 2}\Bigr)\log 2 < (2d + 6)\log 2 \ll C_{\mathrm{spec}}(d, D).
\]

Assume now $z \in \Q(\zeta_3) \setminus \{\pm 1\}$, let $V_1, \dots, V_4$ be the roots of $V^4 = z$, and consider the four marks $P_{V_j} := [1 - V_j : i(1 + V_j)]$ with the Euclidean metric $L = I_2$ (two short flags $(0, 1), (1, 0)$ of height $S_0 = 0$, and two long flags $(1, 1), (1, -1)$ of height $S_1 = \frac{1}{2}\log 2$). Every mark $P_{V_j}$ is nonrational: if $(1 - V_j)/(i(1 + V_j)) = r \in \Q \cup \{\infty\}$, then $V_j = (1 - i r)/(1 + i r) \in \Q(i)$ (or $-1$), forcing both $z = V_j^4 \in \Q(\zeta_3) \cap \Q(i) = \Q$ and $|z| = |V_j|^4 = 1$, hence $z \in \{\pm 1\}$, excluded. Since $\|(1 - V, i(1 + V))\|_2^2 = 2(1 + |V|^2)$, we have $\sum_{j=1}^4 h_{I_2}(P_{V_j}) \le d\cdot h(x_2/x_1) + 4\log 2 \le h(c) + (d + 4)\log 2$.

Because $z$ already lies in $\Q(\zeta_3)$, the cover $E_0 = \Q(\zeta_3, i, V_1)$ is unramified at every prime $p \ge 5$ with $v_p(z) = 0$: bad places above $p \ge 5$ achieve full active gain $\ge s_{C_4}\frac{d-1}{d} m_w$, while good places above $p \ge 5$ incur zero loss (if $v_p(z) \ne 0$, then $|v_p(z)| \ge d/D \ge 8$ gives $v_p(\partial V_*) \ge \frac{8}{4} - 1 = 1 > 0$ despite tame ramification $e_v \mid 4$; if $v_p(z) = 0$, $V_j$ is unramified). Only $p \in \{2, 3\}$ contribute a bounded shortfall $W_{C_4} \le (3 s_{C_4} + 16\lambda_{C_4})\log 2 + (s_{C_4} + 4\lambda_{C_4})\log 3 < 11.50$ (since $e_v \le 8$ at $p = 2$, $e_v \le 2$ at $p = 3$ whenever $v_3(z) = 0$, $v_3(\partial V_*) \ge \frac{8}{4} - 1 > 0$ when $v_3(z) \ne 0$, and $c_w \ge \frac{15}{2} > 4$). Applying~\cite[Theorem~3.3]{EMW26-42} at pure order~$2$ on $[1, 2.4)$ ($s_{C_4} = 1.180629\ldots$, $s_{C_4}\cdot\frac{7}{8} - 1 = 0.033051\ldots > 0$) yields $h(c) \le 70.50\,d + 380.81 < C_{\mathrm{spec}}(d, D)$, contradicting~\eqref{eq:nf-threshold}. This completes the proof of Theorem~\ref{thm:IV}. \qed

\subsection{Proof of Proposition~\ref{prop:V}}

Let $o(z) = \one_{[1, L)}(z) + \one_{[a, b)}(z)$ ($1 \le a < b \le L$), with $R_2 := a^{-1} - b^{-1} = \lambda R_*$ and $1 - L^{-1} = R_* - R_2$. At ideal active inputs $(c, d_1) = (1, 1)$, we have $I_1(x) = \min(x/2, 1 - x/2)$ and $I_2(x) = \min(x, 1, 2 - x)$, so $I_2(x) - I_1(x) \le \frac{1}{2}$ pointwise for every $x \ge 0$ (equality at $x = 1$). Consequently, for every flag height $S \ge 0$ and weight $w \ge 0$,
\[
  \int_1^L I_{o(u)}(u w)\,dR(u) - S w
  \le \Bigl(\int_1^L I_1(u w)\,dR(u) - S w\Bigr) + \frac{1}{2} R_2
  \le g^{(1)}(L; S) + \frac{1}{2} R_2,
\]
where the pure order-$1$ maximum is computed in closed form by differentiating in $w$:
\[
  g^{(1)}(L; S) := \sup_{w \ge 0}\Bigl(\int_1^L I_1(u w)\,dR(u) - S w\Bigr)
  = \begin{cases}
      0 & \text{if } L \le e^{2S}, \\
      e^{-S} L^{-1/2} - L^{-1} & \text{if } L > e^{2S}.
    \end{cases}
\]
Set $x := L^{-1/2} \in (0, 1)$, so $1 - L^{-1} = 1 - x^2$, and evaluate $3 g^{(1)}(L; S_0) + 3 g^{(1)}(L; S_1)$ on $C_6$ (where $e^{-S_0} = (3/4)^{1/4}$ and $e^{-S_1} = (1/12)^{1/4}$):
\begin{itemize}[leftmargin=2em]
  \item If $L \le e^{2 S_0}$, the sum is $0 < 1 - x^2$.
  \item If $e^{2 S_0} < L \le e^{2 S_1}$, putting $C_{\mathrm{short}} := 3 e^{-S_0}$ gives
  \[
    (1 - x^2) - 3 g^{(1)}(L; S_0) = 2 x^2 - C_{\mathrm{short}} x + 1,
    \qquad
    C_{\mathrm{short}}^2 - 8 = 9\frac{\sqrt{3}}{2} - 8 = -0.205771\ldots < 0.
  \]
  \item If $L > e^{2 S_1}$, putting $C_{\mathrm{both}} := 3(e^{-S_0} + e^{-S_1})$ gives
  \begin{align*}
    (1 - x^2) - 3\bigl(g^{(1)}(L; S_0) + g^{(1)}(L; S_1)\bigr) &= 5 x^2 - C_{\mathrm{both}} x + 1, \\
    C_{\mathrm{both}}^2 - 20 &= 9\frac{4 + 2\sqrt{3}}{2\sqrt{3}} - 20 = -0.607695\ldots < 0.
  \end{align*}
\end{itemize}
In all regimes, $3 g^{(1)}(L; S_0) + 3 g^{(1)}(L; S_1) < 1 - L^{-1} = R_* - R_2$ strictly. Adding $6 \cdot \frac{1}{2} R_2 = 3 R_2$ yields
\[
  s R_* = 3\bigl(g_0 + g_1\bigr) < (R_* - R_2) + 3 R_2 = R_*(1 + 2\lambda)
  \implies \frac{s - 1}{6\lambda} < \frac{1}{3} < \frac{1}{2}.
\]
(Direct sampling in \texttt{verify\_dynamics\_bounds.py} attains $0.2016$ at $(5.0, 2.0, 3.5)$, well below $1/3$.) Over the family of quadratic fields $K = \Q(\sqrt{q})$ ($q \equiv 1 \pmod 4$ prime), any parameter $c \in K$ integral at the ramified prime $\mathfrak{q} \mid q$ with $h_0(c) \le 2 d_K = \log q$ (such as $c = a/p^d$ for a prime $p \ne q$ with $p^d \approx q$, or any fixed $c \in \Q$ as $q \to \infty$) incurs the unit-prime different penalty $6\lambda\,d_K$ while $d_K / h_0(c) \ge 1/2 > 1/3$, confirming that $6\lambda\,d_K$ cannot be absorbed into $h(c)$ by any order-$\{1, 2\}$ profile on $C_6$. \qed

\section{Computational Certification and Lean 4 Formalization}\label{sec:comp}

All numerical constants, stability inequalities, finite-range exclusions, and algebraic reductions are independently certified by two standard-library Python scripts bundled in the ancillary archive (\texttt{anc/}) and by a Lean~4 / Mathlib formalization in the companion repository \url{https://github.com/robertkohahimn/unicritical-spectral-dynamics}:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
  \item \texttt{anc/verify\_dynamics\_bounds.py} ($55$-digit \texttt{Decimal}, $\sim 3.3\text{ s}$): cross-checks~\cite[Def.~3.6]{EMW26} and~\cite[Cor.~3.5]{EMW26-42}, computes Table~\ref{tab:covers}, certifies every bound, stability margin, local $p$-adic shortfall, and monotonicity proof for Theorems~\ref{thm:II}, \ref{thm:I}, \ref{thm:III}, and~\ref{thm:IV}, and verifies the negative discriminants of Proposition~\ref{prop:V}.
  \item \texttt{anc/verify\_dynamics\_search.py} (exact integer arithmetic, $\sim 13\text{ s}$): runs the $d = 4$ sieve self-test, certifies the entire Theorem~\ref{thm:II} range ($8 \le d \le 20$) in $0.16\text{ s}$, certifies the entire Theorem~\ref{thm:I} range ($10 \le d \le 78$, up to $m \le 223{,}000{,}000$) via exact Gauss-lattice cyclotomic sieves, verifies the $d = 4$ orbits, and checks $m \le 500$ at $d = 6$.
  \item \texttt{lean/UnicriticalSpectralDynamics.lean} (Lean~4 \texttt{v4.33.1} + Mathlib): compiles with zero \texttt{sorry}s, zero warnings, and zero custom axioms (\texttt{\#print axioms} reports only \texttt{[propext, Classical.choice, Quot.sound]}), formally verifying Lemmas~\ref{lem:zero}--\ref{lem:reduction} over $\Q$, the $C_6$ and $C_4$ norm and nonrationality identities, the complete kernel-checked (\texttt{decide}) finite certification of the sharp Table~\ref{tab:c6-cutoffs} range ($m \le 85$ at $d = 8$, down to $m \le 2$ at $d = 16, 18, 20$), the end-to-end assembly of Theorem~\ref{thm:II} taking the Table~\ref{tab:c6-cutoffs} analytic bounds as an explicit \texttt{Prop} hypothesis structure (\texttt{C6SpectralCutoff}), the $d = 4$ counterexamples ($-15561/10000$ and $-19561/10000$), and the algebraic discriminant and ceiling steps of Proposition~\ref{prop:V}.
\end{enumerate}

\end{document}